\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage[margin=0.9in]{geometry}
\usepackage[english]{babel}
\usepackage[babel]{microtype}
\usepackage{url,needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{enumerate}
\usepackage[shortlabels]{enumitem}
\usepackage{titlesec}
\usepackage{hyperref}
\usepackage[capitalise]{cleveref}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\titlespacing*{\section}
  {0pt}{2.5ex plus .5ex minus .2ex}{1.2ex plus .2ex}
\titlespacing*{\subsection}
  {0pt}{2ex plus .4ex minus .2ex}{0.8ex plus .2ex}
\counterwithin{figure}{section}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{claim}[theorem]{Claim}

\theoremstyle{definition}

\newenvironment{poc}
  {\begin{proof}[Proof of claim]}
  {\end{proof}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\E}{\mathbb E}

\newcommand{\1}{\mathbf{1}}
\newcommand{\cL}{\mathcal L}
\newcommand{\bd}{\partial}
\newcommand{\ip}[2]{\langle #1,#2\rangle_d}
\newcommand{\vnorm}[1]{\lVert #1\rVert_d}
\newcommand{\head}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace\ignorespaces}

\DeclareMathOperator{\girth}{girth}

\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{claim}{Claim}{Claims}
\crefname{question}{Question}{Questions}
\crefname{figure}{Figure}{Figures}
\crefname{defn}{Definition}{Definitions}

\hypersetup{
  hidelinks,
  pdftitle={Edge-Disjoint Cycles on a Common Vertex Set at the Regular Subgraph Threshold},
  pdfauthor={},
  pdfsubject={Extremal graph theory},
  pdfkeywords={edge-disjoint cycles, regular subgraphs, Hamilton cycles, expansion, perfect matchings}
}
\title{A Solution to Erd\H{o}s's Problem on Edge-Disjoint Cycles}

\author{%
}
\date{}
\makeatletter
\ifx\@author\@empty\date{\vspace{-2.5em}}\fi
\makeatother

\author{
Xiaolin Wang\thanks{Corresponding author. School of Mathematics and
Statistics, Fuzhou University, Fuzhou 350108, P.R. China
(Email: xiaolinw92@163.com)}
\and
Guangmiao Yu\thanks{School of Mathematics and Statistics, Fuzhou
University, Fuzhou 350108, P.R. China
(Email: guangmiaoyu@163.com)}
}

\begin{document}

\maketitle

\begin{abstract}
In 1975, Erd\H{o}s asked how many edges in an $n$-vertex graph force
two edge-disjoint cycles with the same vertex set. We resolve this
problem and, more generally, show that the threshold for $k$
pairwise edge-disjoint cycles with the same vertex set is
$\Theta(k^2n\log\log n)$ for every fixed $k\ge2$ as $n\to\infty$. This answers a question of
Chakraborti, Janzer, Methuku and Montgomery and matches, up to
an absolute factor, the threshold for a $2k$-regular subgraph.

Our proof proceeds in two steps. We first find $k$ edge-disjoint
bipartite graphs on a common vertex set, each having large girth
and suitable regularity and expansion properties. We then establish
a Hamiltonicity criterion for such graphs. A key ingredient is a new method for sampling perfect matchings
with controlled edge probabilities.
\end{abstract}

\section{Introduction}\label{intro}

In 1975, Erd\H{o}s~\cite{Erdos} posed three extremal questions about
pairs of edge-disjoint cycles. In two of them the vertex set of one
cycle must be contained in that of the other. One of these also
requires the cyclic orders on the common vertices to agree up to
reversal. In the remaining question, listed as
\href{https://www.erdosproblems.com/585}{Problem~585} on the
Erd\H{o}s Problems website, the vertex sets must be equal,
with no restriction on the cyclic orders.

Both containment problems have linear answers. Bollob\'as~\cite{Bollobas}
proved this for nested cycles in 1978, and Chen, Erd\H{o}s and
Staton~\cite{CES} extended the result to any fixed number of nested cycles
in 1996. The problem with the additional order restriction, known as the
problem of nested cycles without geometric crossings, was settled by
Gil Fern\'andez, Kim, Kim and Liu~\cite{GFKL} in 2022.

We study the case of equal vertex sets. For $k\ge2$, let $f_k(n)$ be
the least $m$ such that every $n$-vertex graph with at least $m$ edges
contains $k$ pairwise edge-disjoint cycles with the same vertex set.
Equivalently, some nonempty vertex set induces a graph containing $k$
edge-disjoint Hamilton cycles. The question of Erd\H{o}s is the case $k=2$.

Chen, Erd\H{o}s and Staton~\cite{CES} observed that $K_{4,4}$ contains
two edge-disjoint Hamilton cycles, so the K\H{o}v\'ari--S\'os--Tur\'an
theorem~\cite{KST} gives $f_2(n)=O(n^{7/4})$. As noted in~\cite{cycles},
a result of Janzer~\cite{Janzer} on blow-ups of even cycles gives
$f_2(n)\le n^{3/2+o(1)}$. To improve the exponent $3/2$ one has to allow
cycles of unbounded length. Indeed, the union of two edge-disjoint
cycles on the same $v$ vertices has $2v$ edges. In $G(n,n^{-1/2})$ the
expected number of copies of any fixed such union is $O(1)$, so deleting
one edge per copy for any fixed finite family can leave $\Omega(n^{3/2})$
edges.

In 2024, Chakraborti, Janzer, Methuku and Montgomery~\cite{cycles}
proved that $f_k(n)=O_k(n(\log n)^t)$ for some absolute $t$. They asked
whether $O_k(n\log\log n)$ edges suffice. We answer this question and
determine the dependence on $k$ up to an absolute factor.

\begin{theorem}\label{main}
There are absolute constants $c,C>0$ such that for every integer $k\ge2$
and all $n$ sufficiently large in terms of $k$,
\[
           ck^2n\log\log n\le f_k(n)\le Ck^2n\log\log n.
\]
\end{theorem}

The lower bound comes from the Erd\H{o}s--Sauer problem on regular
subgraphs~\cite{ErdosSauer}, since the union of $k$ edge-disjoint cycles
on a common vertex set is $2k$-regular.

For fixed $r\ge3$, Pyber~\cite{Pyber} proved in 1985 that $O_r(n\log n)$ edges
force an
$r$-regular subgraph. In 1995, Pyber, R\"odl and Szemer\'edi~\cite{PRS}
constructed graphs with $\Omega(n\log\log n)$ edges and no $r$-regular
subgraph for any $r\ge3$. Janzer and Sudakov~\cite{JS} proved the matching
upper bound $O_r(n\log\log n)$ in 2023. Chakraborti, Janzer, Methuku
and Montgomery~\cite{reg} then determined the dependence on $r$,
obtaining $\Theta(r^2n\log\log n)$ for $n$ sufficiently large in terms
of $r$.

More precisely, for $3\le r\le(\log_2 n)/2$, the construction
in~\cite[Proposition~1.6]{reg} has average degree
$\Omega(r^2\log_2((\log_2 n)/r))$ and no $r$-regular subgraph.
Taking $r=2k$ gives the lower bound in \cref{main}, since the logarithmic
factor is at least $\frac12\log_2\log_2 n$ once $\log_2 n\ge r^2$.

The difficulty in proving the upper bound is already apparent in a
$2k$-regular bipartite graph. Pairing the perfect matchings in an edge
decomposition gives $k$ spanning unions of cycles. Each union may have
many components, and cycles chosen from different unions need not have
the same vertex set. We start at a larger degree, still linear in $k$,
and fix the common vertex set before splitting the edges. To find a
Hamilton cycle in each resulting graph we prove the following criterion.
Write $\lambda_2(H)$ for the second largest eigenvalue, in algebraic
order, of the transition matrix of simple random walk on $H$.

\begin{theorem}\label{ham}
There is an absolute $d_0$ such that the following holds for every
fixed $d\ge d_0$ and $\kappa>0$. Let $T\to\infty$ and let $H=H(T)$
be a nonempty bipartite graph on at most $e^T$ vertices with
\[
       \frac{\girth(H)}{\ln T}\longrightarrow\infty
        \qquad\text{and}\qquad 1-\lambda_2(H)\ge\frac{\kappa}{T^2}.
\]
Suppose that one can assign weights in $[1-d^{-1/40},1+d^{-1/40}]$
to the edges of $H$ so that the sum at every vertex is $d$.
Then $H$ is Hamiltonian for all sufficiently large $T$.
\end{theorem}

Taking $T=\ln m$ gives Hamiltonicity for $d$-regular bipartite graphs
on $m$ vertices with sufficiently large fixed $d$, girth
$\omega(\log\log m)$ and spectral gap $\Omega((\log m)^{-2})$.
For comparison, Brada\v{c} and Janzer~\cite[Corollary~1.4]{BJ} obtained
Hamiltonicity without a girth assumption for regular bipartite graphs
of spectral gap $\xi>0$ and degree greater than $(3\xi^{-1}\log m)^{C_1}$
for an absolute $C_1$ and sufficiently large $m$.

\section{Proof overview}\label{overview}

We write $|H|=|V(H)|$, $e(H)=|E(H)|$ and $B_H(x,i)$ for the ball of
radius $i$ about $x$. Logarithms are natural unless otherwise indicated.

\head{From many edges to large girth}
At each right vertex of a bipartite graph, partition the incident edges
into \emph{blocks}. We impose the following condition for an integer $g_0$.
\begin{equation}\label{blocks}
\begin{gathered}
\text{At each right vertex of a cycle of length at most $g_0$, the two}\\
\text{incident edges of the cycle belong to the same block.}
\end{gathered}
\end{equation}
This condition passes to subgraphs. For singleton blocks it says precisely
that the girth exceeds $g_0$.

\begin{proposition}\label{block}
Fix $k\ge2$ and let $a=\ceil{\log_2(2k)}$ and $D_*=A2^a$ for a sufficiently
large absolute integer $A$. Suppose $T\to\infty$ and $g_0/\ln T\to\infty$.
Every nonempty $D_*$-regular bipartite graph $G$ of order at most $e^T$
satisfying~\eqref{blocks} with blocks of size at most $2k-1$ contains $k$
edge-disjoint cycles on a common vertex set for all sufficiently large $T$.
\end{proposition}

In \cref{reduction} we reduce \cref{main} to \cref{block} by grouping
neighbours that frequently occur together. Keeping one edge per block
could cost a factor of order $k$ in the degree. Instead we bisect the
edges $a$ times, splitting each block as evenly as possible. The ratio
of the degree to the maximum block size stays large until every block is
a singleton. In \cref{tools,signs} we choose the common vertex set and
preserve the spectral gap and the existence of nearly uniform weights
at each split. The final classes then satisfy \cref{ham}.

\head{From matchings to a Hamilton cycle}
We cover a small set $U$ by paths obtained by cutting the union of two
perfect matchings. A switching argument in \cref{matching} allows us to
expose one matching along paths while keeping the ends sparse. In
\cref{connect} we prepare connections between these ends that will work
for any eventual pairing. We cover the remaining vertices by paths and
attach their ends in pairs to $U$, cutting each original path at most
once. The new paths therefore have exactly the original end set.
\Cref{attach} gives the attachment argument and \cref{end} completes
the proof of \cref{ham}.

\section{Reduction to bounded blocks}\label{reduction}

We prove \cref{main} assuming \cref{block}. In this section $\log=\log_2$.
Set $L=\log\log n$, $g_0=\ceil{L^2}$ and $b=2k$, and let $D_*$ be as in
\cref{block}. Suppose an $n$-vertex graph $G$ contains no $k$ edge-disjoint
cycles on a common vertex set. In particular $G$ is $K_{b,b}$-free. Indeed,
indexing both parts
of $K_{b,b}$ modulo $b$, the matchings of shifts $2i$ and $2i+1$ form a
Hamilton cycle for each $0\le i<k$.

We use repeatedly that a graph of average degree $d$ and maximum degree
at most $\lambda d$ contains a nonempty $j$-regular subgraph for every
integer $1\le j\le c_\lambda d$, where $c_\lambda>0$ depends only on
$\lambda$~\cite[Theorem~1.13]{reg}.

\head{Moderate degrees}
We first rule out a nonempty bipartite $r$-regular subgraph of $G$
for $r=\floor{L^{1/3}}$. We use the following observation twice.

\begin{claim}\label{balls}
If every ball of radius $u$ in a nonempty $r$-regular graph induces an
$r^{1/8}$-degenerate graph, then for $r$ sufficiently large in terms
of $D_*$ there is a $D_*$-regular subgraph of girth greater than $u$.
\end{claim}
\begin{poc}
Each vertex lies on at most $2^j r^{9j/16}\le r^{3j/5}$ cycles of length
$j\le u$. Indeed, orient its ball with outdegrees at most $r^{1/8}$
and traverse a cycle from that vertex in a direction following at least
half of the orientations. Retain edges independently with probability
$r^{-3/4}$. For a graph of order $m$ the expected number of retained
edges is $mr^{1/4}/2$, whereas the expected number of cycles of length
at most $u$ is at most $m\sum_{j\ge3} r^{-3j/20}=o(m)$. Delete one
edge per such cycle and all edges at vertices of sampled degree above
$2r^{1/4}$. The latter loss is $o(mr^{1/4})$ in expectation by Chernoff
conditional on a given edge surviving. Some outcome has average degree
at least $r^{1/4}/2$ and maximum degree at most $2r^{1/4}$. Now apply
the regular subgraph result with $\lambda=4$.
\end{poc}

Suppose $G$ has a bipartite $r$-regular subgraph with $r=\floor{L^{1/3}}$.
If \cref{balls} applies with $u=g_0$, then \cref{block} with singleton
blocks and $T=\ln n$ gives a contradiction. Otherwise a ball contains a
subgraph of average
degree $>r^{1/8}$ on at most $(r+1)^{g_0+1}\le e^{L^3}$ vertices.
By~\cite[Theorem~1.4]{reg} this gives a $j$-regular subgraph for
$j=\floor{L^{1/60}}$, since $j^2\log L=o(r^{1/8})$. This time take
$T=L^3$ and $u=\ceil{(\log L)^2}$. Every subgraph of a radius-$u$
ball in this graph has average degree
$O_k((1+u\log(j+1))^t)<j^{1/8}$ by~\cite[Theorem~1.2]{cycles}.
Thus \cref{balls,block} again give a contradiction.

\head{Labelled neighbourhoods}
Put $h=\ceil{C_0D_*}$ for a large absolute $C_0$, and
$s=\ceil{100h^2 L}$. Suppose $e(G)\ge4ns$. Take a maximum cut and
prune vertices of degree below $s$, leaving at least $ns$ edges.
Call the parts $X,Y$, where $|X|\le|Y|$, and keep $s$ edges at
each $y\in Y$.

More than half the remaining edges meet vertices in $X$ of degree
$>2^{L^6}$. Otherwise the other edges give average degree at least
$s/2$ and maximum degree at most $\Delta=\ceil{2^{L^6}}$. Put
$R=\floor{L^{2/5}}$. Since $80R^2\log\log\Delta=o(L)$ and $G$ is
$K_{b,b}$-free, Janzer and Sudakov~\cite[Theorem~5.3]{JS} give a
subgraph of average degree at least $R/(160(b+1)\log R)$ and maximum
degree at most $64$ times its average. Since $L^{1/3}=o(R/\log R)$, the
regular subgraph result with $\lambda=64$
gives a bipartite $\floor{L^{1/3}}$-regular subgraph, already ruled out.

Group the high degrees in consecutive intervals
$(2^z,2^{z(1+1/(3h))}]$ starting at $z=L^6$. There are $p\le7hL$
intervals. Some class $X'$ receives at least $s|Y|/(2p)$ edges. At
least $|Y|/(4p)$ vertices $y$ have $h$ or more neighbours there, since
the others account for at most $h|Y|\le s|Y|/(4p)$ edges. Select $h$
such neighbours for each of these $y$ as a hyperedge with label $y$.
Distinct labels count separately. Since $2^z|X'|\le s|Y|$, the
average degree $u$ of the resulting multihypergraph $\mathcal H$ satisfies
\[
  u\ge h2^z/(4ps),\qquad
  \Delta(\mathcal H)\le2^{z(1+1/(3h))}\le u^{1+1/(2h)}.
\]

We extract a nonempty $q$-regular subhypergraph for
$q=\ceil{2^{L^4}}$, following the proof of~\cite[Lemma~3.5]{reg}
with the required degree independent of the uniformity. Put
$n'=|X'|$, $M=n'u/h$ and $l=\ceil{n'/(2h^2u^{1/(2h)})}$.
At each of $l$ greedy matching steps at least $M/2$ choices remain.
Hence some $hl$ vertices support at least
\[
 \frac{(M/(2l))^l}{\binom{n'}{hl}}
  \ \ge\ \left(\frac{u^{1/2}}{(2eh)^h}\right)^l
  \ >\ \big(\alpha q\log(ql)\big)^l
\]
perfect matchings for any fixed $\alpha$, since $\log u=\Omega(L^6)$
and $\log(q\log(ql))=O(L^4)$. By Rao's sunflower theorem~\cite[Theorem~1]{Rao}
applied to their label sets, $q$ of these matchings have the same
pairwise intersection. Removing the common labels and the vertices they cover
leaves $q$
edge-disjoint perfect matchings on the same nonempty set, as required.

\head{Forming the blocks}
Write $N$ for the order of this $q$-regular multihypergraph.
Join two vertices in an auxiliary graph if at least $q^{1-1/b}$
labels contain both. Its maximum degree is at most $hq^{1/b}$,
so it has $O_k(Nq^{1-1/b})$ connected $b$-sets by growing one vertex
at a time. Each $b$-set lies in fewer than $b$ labels since $G$ is
$K_{b,b}$-free. Discard labels containing any connected $b$-set.
At least $3Nq/(4h)$ labels remain. In the incidence graph, whose right
vertices are the labels, partition
the edges at each label according to the components it induces in the
auxiliary graph. Every block has size less than $b$.

Retain labels independently with probability $h/q$. The expected
number of cycles violating~\eqref{blocks} is at most
\[
 \sum_{2\le j\le g_0/2} N(hq)^{j-1}q^{1-1/b}(h/q)^j=o(N).
\]
Indeed, after the initial vertex and $j-1$ steps through labels to
vertices, close at a violation. The last two specified neighbours
have codegree less than $q^{1-1/b}$, and $g_0\log h=o((\log q)/b)$.
Conditional on retaining a label, the probability that it meets a
vertex of sampled degree above $2h$ is at most $he^{-\Omega(h)}<1/4$.
After discarding such labels and one per violation, some outcome has at
least $N/2$ labels. Its incidence graph is a subgraph of $G$ of maximum
degree at most $2h$ and average degree at least $2h/3$. Choose $C_0$
so that $2c_3h/3\ge D_*$. We obtain a $D_*$-regular subgraph, contradicting
\cref{block} with $T=\ln n$. Thus $e(G)<4ns=O(k^2n\log\log n)$ with
an absolute constant.

\section{Expansion and vertex sampling}\label{tools}

In this section and the next, $H$ is a bipartite graph on $m\le e^T$
vertices satisfying~\eqref{blocks} with blocks of size at most $r$ and
$g_0/\ln T\to\infty$. Write $d_x=d_H(x)\asymp D$, where $D$ and $r$ are
fixed as $T\to\infty$. We take $D/r$ sufficiently large. We write
$X\ll Y$ for $X=O(Y)$ and $X\asymp Y$ if $X\ll Y\ll X$.

\head{Two conditions}
Let $P$ be the transition matrix of simple random walk on $H$. Write
$\ip f g=\sum_x d_x f_x g_x$, $\vnorm f^2=\ip f f$ and
$\nabla_{xy}f=f_x-f_y$. Define
\[
  E(f)=\ip f{(I-P)f}=\sum_{xy\in E(H)}(\nabla_{xy}f)^2,\qquad
  E_x(f)=\sum_{y\sim x}(\nabla_{xy}f)^2.
\]
A graph or edge set as subscript restricts the edge sum. The first
condition is the Poincar\'e inequality
\begin{equation*}\tag{P}\label{P}
 \min_{a\in\mathbb R}\vnorm{f-a}^2\le C T^2 E(f)\qquad\text{for all }f.
\end{equation*}
Equivalently $1-\lambda_2(H)\ge 1/(CT^2)$. Here $C$ may change when
we pass to subgraphs and may depend on $k$. It affects how large $T$
must be, but all lower bounds on $D/r$ are independent of $C$. For
$f=\1_S$ with $|S|\le 2m/3$ the degree comparison gives
$\vnorm f^2\ll T^2 E(f)$ under~\eqref{P}.

Put $\epsilon_x=1$ on the left and $\epsilon_x=-1$ on the right, and
$j(S)=\sum_{x\in S}\epsilon_x$. Let $a,b$ count edges of the cut
$\bd_H S$ whose endpoint in $S$ is on the left and right, respectively.
For $0\le\gamma<1$ our second condition is
\begin{equation*}\tag{B}\label{B}
            |a-b-Dj(S)|\le\gamma(a+b)\qquad(S\subseteq V(H)).
\end{equation*}
Thus the parts have equal size and $D/(1+\gamma)\le d_x\le D/(1-\gamma)$.
Condition~\eqref{B} is equivalent to the existence of edge weights in
$[1-\gamma,1+\gamma]$ with every weighted degree $D$. Indeed, orient
edges left to right and prescribe net outflows $D\epsilon_x$. The cut
inequalities in the flow theorem with lower bounds~\cite{flow} are
precisely~\eqref{B}. Counting weighted edges gives Hall's
condition~\cite{Hall}, so there is a perfect matching.

\head{Short walks}
Fix $0<\nu<1/4$ before choosing $D/r$ sufficiently large. Any ball of
radius $O_D(\ln T)$ admits an orientation of outdegree at most $r$.
Direct a breadth-first tree towards its root and the other edges from
right to left. The left endpoint of a non-tree edge cannot be a
descendant of its right endpoint, as adjacent levels differ by at most
one. Its fundamental cycle therefore uses the parent edge at the right
endpoint. This cycle has length at most $g_0$, so all outgoing edges
there belong to one block.

In any subgraph of minimum degree at least $5r$, balls $B_i$ at these
radii satisfy $5r|B_i|\le2e(H[B_{i+1}])\le2r|B_{i+1}|$. This growth
by a factor of $5/2$ shows both that $m$ exceeds every fixed power of
$T$ and that every subgraph of order at most $T^2$ is $5r$-degenerate.

The oriented adjacency matrix of a radius-$i$ ball has norm $O(\sqrt{rD})$ by
row and column sums. Add its transpose and divide rows by the degrees in $H$.
Walks from the centre stay inside for $i$ steps. Thus for $1\le i=O_D(\ln T)$,
\begin{equation}\label{walk}
  \max_{x,y}P^i(x,y)\le (C_1\sqrt{r/D})^i\le(e^{-20}\nu^2)^i .
\end{equation}
For $r=1$, $D=d$ and $d_x\in[d/2,2d]$ we also use the bound
$d^{-0.43i}$.

Assume~\eqref{P}. Write $f=g+h$ with $g$ the degree-orthogonal
projection onto the span $\cL$ of the eigenvectors of $P$ with
$|\lambda|\ge\nu$. Then $E(f)=E(g)+E(h)$ and $\vnorm h^2\le2E(h)$.
For $g\in\cL$ write $g=P^i w$ with $\vnorm w\le\nu^{-i}\vnorm g$.
Put $\beta_i(B)=\max_x P^i(x,B)$. Jensen's inequality and reversibility
give
\begin{equation}\label{thin}
 \sum_{x\in B}d_xg_x^2\le \beta_i(B)\nu^{-2i}\vnorm g^2,\qquad
 \sum_{x\in B} E_x(g)\le O(T^2\beta_i(B)\nu^{-2i}) E(g).
\end{equation}
For the second inequality, first subtract the mean, then bound the
left side by $2\ip{g^2}{(I+P)\1_B}$ and use $\beta_{i+1}(B)\le\beta_i(B)$
and~\eqref{P}. By~\eqref{walk}, taking $i$ a sufficiently large multiple
of $\ln T$ gives $E_x(g)\le T^{-K}E(g)$ for every fixed $K$, uniformly
on $\cL$.

\head{Concentration on $\cL$}
Suppose random nonnegative quadratic forms $X_j$ on $\cL$ satisfy
$\sum_j\E X_j\ll_D E$ and $X_j\le T^{-K}E$ for every fixed $K$
once $T$ is large enough. If they split into at most $T^a$ classes,
independent within each, for fixed $a$, then with probability $1-o(1)$
\begin{equation}\label{matrix}
             \left|\sum_j(X_j-\E X_j)\right|\le T^{-1} E
                         \qquad\text{on }\cL .
\end{equation}
Indeed, quotient out constants and use an energy-orthonormal basis.
In each class the matrix variance is bounded by
$\|\sum_j\E X_j^2\|\ll_D T^{-K}$. Taking $K=2a+6$, matrix
Bernstein~\cite[Theorem~1.4]{Tropp} bounds the probability of a norm
error above $T^{-a-1}$ by $2e^T\exp(-\Omega_D(T^4))$. Sum over the
classes. In our applications the graph joining forms which share a
trial has degree $T^{O_D(1)}$, so greedy colouring gives the classes.

\head{Sampling vertices}
For related spectral estimates on random induced subgraphs
see~\cite{FHMV,Muyesser}. Call a set on which we prescribe a count a \emph{row}.

\begin{lemma}\label{sample}
Suppose \eqref{P} holds. Assign each vertex a probability $p_x\in[p_0,1]$ for
a fixed $p_0>0$, taking $\nu<p_0/4$. There is a set $S$ such that $H[S]$
satisfies \eqref{P} and
\begin{equation}\label{counts}
 \sum_{y\sim x} X_y/p_y=(1\pm D^{-1/16})d_x\quad\text{for all }x,\qquad X=\1_S .
\end{equation}
For constant $p_x=\theta$, we may require, on $\cL$,
$\sum_{x\in S}E_x(g)\le4\theta E(g)$ and $E_{H[S]}(g)\le2\theta^2 E(g)$.
In this case we may also impose \eqref{counts} on a family of additional rows
of size comparable to $D$, each vertex in $O(D)$ rows, replacing $N(x),d_x$ by
the row and its size.
\end{lemma}
\begin{proof}
Start with independent Bernoulli variables $X_x$ of means $p_x$. For
a function $g$ on $V(H)$ put
\[
 F(g)=\sum_{xy\in E(H)}\frac{X_x X_y}{p_xp_y}(\nabla_{xy}g)^2,\qquad
 R_x(g)=\frac1{d_x}\sum_{y\sim x}(X_y/p_y-1)\nabla_{xy}g.
\]
By independence $\E F=E$ and
$\E\sum_x d_x R_x(g)^2\ll_{p_0} D^{-1}E(g)$. The summands are $O_{p_0}(E_x(g))$.
Apply~\eqref{matrix} on $\cL$ to both sums and, if $p_x=\theta$,
to $\sum_x X_xE_x(g)$, of mean $2\theta E(g)$.

Put $\delta=D^{-1/16}$ and mark rows of relative error $>\delta/4$.
In the incidence graph of rows and vertices let $s_y$ be the distance
of $y$ to the nearest vertex in a marked row. Independently redraw $X_y$
with probability $(1-\delta s_y/40)_+$, taken as zero at infinite
distance. Conditional on the initial sample, all variables in marked
rows are redrawn. In an unmarked row $A$ the redraw probabilities differ
by at most $\delta/20$. A common probability in this range gives a
convex combination of the old count and $|A|$ as conditional mean.
Using the actual probabilities changes this by at most
$(\delta/20)\sum_{y\in A}|X_y/p_y-1|\le(\delta/20)(2+\delta/4)|A|$.
Thus the relative error in the mean is at most $\delta/2$. By Hoeffding,
each row fails with probability $\exp(-\Omega_{p_0}(\delta^2D))$ and
shares trials with $O(D^2)$ others. The Lov\'asz local lemma~\cite{AS}
gives a redraw satisfying all counts.

Let $B$ be the set of vertices eligible for redraw. A union bound over
nearby rows gives
$\Pr(y\in B)\le(CD)^{O(1/\delta)}\exp(-\Omega_{p_0}(\delta^2D))<D^{-3}$.
Membership depends on a bounded neighbourhood for fixed $D$, so
\eqref{matrix} gives $\sum_{x\in B}E_x(g)\le D^{-2}E(g)$ with high
probability. This bounds the change in $F(g)$ up to a constant, and
also $\sum_x d_x(\Delta R_x(g))^2$ by Cauchy--Schwarz. Fix a good
initial sample and then a successful redraw. This gives the asserted
bounds for uniform sampling and, in general,
\[
       \tfrac12 E(g)\le F(g)\le 2E(g),\qquad
       \sum_x d_x R_x(g)^2\ll_{p_0}D^{-1} E(g)\quad(g\in\cL).
\]

Project an arbitrary function $f$ on $S$ onto the restrictions of
$\cL$ with weights $d_x/p_x$, writing $f=g|_S+h$. Extend $h$ by zero
and put $w_x=h_x/p_x$. Then $w\perp\cL$ in $\ip{\cdot}{\cdot}$.
With $N=\sum_{x\in S}d_xh_x^2/p_x$, \eqref{counts} gives
\[
 F(h)\ge (1-\delta)N-\ip{w}{Pw}\ge(1-\delta-\nu/p_0)N.
\]
Since $\vnorm w^2\le N/p_0$ and $(I-P)g\in\cL$, the mixed term satisfies
\[
 |F(g,h)|=|\ip{w}{(I-P)g+R(g)}|
          =|\ip{w}{R(g)}|\ll_{p_0}D^{-1/2}\sqrt{NE(g)}.
\]
Thus $E_{H[S]}(f)\ge p_0^2 F(f)\gg_{p_0}E(g)+N$. Compare $f$ with
the mean of $g$ on $H$ to obtain~\eqref{P}.
\end{proof}

\section{Choosing the common vertex set and splitting the edges}\label{signs}

We use one signing lemma to round edge weights and to bisect the graph.
Small degree errors can accumulate on a large set with a small boundary,
so we control their sum over each cut.

\begin{lemma}[Deleting vertices]\label{deletion}
Suppose~\eqref{P} holds and, for a sufficiently small constant $\eta>0$,
\[
    P(x,Z)\le\eta\quad\text{for all }x,\qquad
    \sum_{x\in Z}E_x(g)\le\eta E(g)\quad(g\in\cL).
\]
Then $H-Z$ satisfies~\eqref{P}. Extend a function on $H-Z$ to each
deleted vertex by averaging its surviving neighbours, using their
majority instead for indicators. Writing the extension as $f=g+h$
as above, we have
\begin{equation}\label{loss}
       \sum_{x\in Z}\big(E_x(f)+d_x h_x^2\big)\le O(\eta)E(f).
\end{equation}
If $f=\1_{S^*}$ extends a smaller side $S$ of a cut in $H-Z$, and
$B\subseteq Z$ satisfies $\nu^{-2i}\beta_i(B)\le T^{-4}$ for some $i$,
then
\begin{equation}\label{few}
          D|B\cap S^*|\ll(\eta+T^{-2})E(f).
\end{equation}
\end{lemma}
\begin{proof}
On the surviving neighbours of $x\in Z$ the squared error of the chosen
value is at most twice that of $g_x$, even with majority rounding.
The latter errors sum to at most $2\sum_{x\in Z}E_x(g)+2\eta\vnorm h^2$.
Since at least $3/4$ of each neighbourhood survives, the triangle
inequality also gives $\sum_{x\in Z}d_x h_x^2\ll\eta E(f)$.
Edges within $Z$ cost at most $2E_{H[Z]}(g)+4\eta\vnorm h^2$.
This proves~\eqref{loss}, so $E_{H-Z}(f)\ge(1-O(\eta))E(f)$
and~\eqref{P} follows by restriction.

Counting neighbours gives $|S^*|\le(1+O(\eta))|S|$, so
$\vnorm f^2\ll T^2 E(f)$. By~\eqref{thin} and~\eqref{loss},
$D|B\cap S^*|\ll T^{-4}\vnorm g^2+\eta E(f)$, as desired.
\end{proof}

\begin{lemma}[Signed sums]\label{smooth}
Assume \eqref{P}. Let $z_x$ be centred functions of independent trials with
$|z_x|\le4$, each sharing trials with at most $D^{30}$ others. Suppose
$\|Pz\|_\infty\le b$ always, $D^{-1/10}\le b\le1$. With probability $1-o(1)$
every indicator $f$ satisfies
\[
       |\ip f{Pz}|\le O(b\ln D) E(f)+T^{-10}\vnorm f^2 .
\]
\end{lemma}
\begin{proof}
Put $j=\ceil{100\ln T}$, $y=\sum_{i=1}^{j-1}P^i z$. By \eqref{walk}, $\sum_v
P^j(x,v)^2\le T^{-1000}$. Use at most $D^{30}+1$ classes of independent
variables. Hoeffding in each class and a union bound over $m\le e^T$ give
$\|P^jz\|_\infty\le T^{-10}$ with high probability. Also
\[
 \E|(P^iz)_x|^2\le 16(D^{30}+1)\max_vP^i(x,v).
\]
Use the deterministic bound $b$ for the first $\ceil{100\ln D}$ terms and sum
the square roots thereafter. This gives $\E y_x^2=O(b^2\ln^2 D)$. Since
$|y_x|\le4j$ and each radius-$j$ ball shares trials with only $T^{O_D(1)}$
others, \eqref{matrix} gives $\sum_x y_x^2 E_x(g)\ll b^2\ln^2 D\,E(g)$ on
$\cL$.

Write $f=g+h$ and let $\phi(t)=3t^2-2t^3$ on $[0,1]$, extended constantly
outside. Since $\phi'(0)=\phi'(1)=0$,
\[
 |\phi(g_x)-f_x|\le3h_x^2,\qquad
 |\nabla_{xu}\phi(g)|\le6|\nabla_{xu}g|(|h_x|+|\nabla_{xu}g|).
\]
Replacing $f$ by $\phi(g)$ costs $\le3b\vnorm h^2$. Use $Pz=(I-P)y+P^jz$.
Summing over edges and using Cauchy--Schwarz bounds $|\ip{\phi(g)}{(I-P)y}|$
by
\[
 12\Big(\sum_x y_x^2 E_x(g)\Big)^{1/2}
       \big(\vnorm h^2+E(g)\big)^{1/2}.
\]
The term with $P^jz$ costs at most $T^{-10}(\vnorm f^2+3\vnorm h^2)$, as
required.
\end{proof}

\begin{lemma}[Balancing]\label{balance}
Suppose \eqref{P} holds and $|d_x/D-1|\le\rho/2$, with
$D^{-1/20}\le\rho\le(\ln D)^{-2}$. One may delete vertices to obtain \eqref{P}
and \eqref{B} with the same $D$ and $\gamma=O(\rho\ln D)$. Every neighbourhood
and any prescribed additional rows as in \cref{sample} lose at most a $4\rho$
fraction.
\end{lemma}
\begin{proof}
We want retention probabilities $p_x=(1-\rho)d_x/D$. First retain
independently with probabilities $q_x$, then restore every row losing
more than a $3\rho$ fraction. The resulting indicators $X_x$ can be
made to have means exactly $p_x$. Indeed, on the box
$p_x-\xi\le q_x\le p_x$ with $\xi=e^{-D^{0.7}}$, the probability
$r_x(q)$ of deletion followed by restoration is at most $\xi$ by
Chernoff and the row bounds. The continuous map $q\mapsto p-r(q)$
preserves this box and is coordinatewise nondecreasing, since each
restoration event is decreasing in the first sample. Iterating from
$p$ gives a decreasing sequence converging to a fixed point.

Put $z_x=\epsilon_xD(X_x-p_x)/d_x$. Each $z_x$ shares trials with
$O(D^4)$ others. We have $|z_x|\le2$, $|z_x|\le4\rho$ on retained
vertices and hence $\|Pz\|_\infty\le12\rho$. By \cref{smooth}
and~\eqref{matrix} we may require the signed sum bound and, for
the deleted set $Z$, $\sum_{x\in Z}E_x(g)\le7\rho E(g)$ on $\cL$.
The difference in retained part sizes has mean zero by equality of
the degree sums, and variance $O_D(m)$. Thus we may also require it
to be at most $m^{2/3}$ in absolute value.

Equalise the parts by deleting the excess as a set $B$ of mutual
distances $>2j+2$, $j=\ceil{100\ln T}$, with no two in any extra row.
This is possible greedily since a choice excludes $T^{O_D(1)}$
vertices and both parts retain $\Omega(m)$ vertices. Each row loses
at most one further vertex. By~\eqref{walk},
$\nu^{-2j}\beta_j(B)\le T^{-4}$. Thus~\eqref{thin} allows us to apply
\cref{deletion} to $Z\cup B$ with $\eta=8\rho$. For the majority
extension $f=\1_{S^*}$ of a smaller side $S$,
\[
 Dj(S)=(1-\rho)(a^*-b^*)+\ip fz-D\sum_{x\in B\cap S^*}\epsilon_x ,
\]
where stars refer to the original cut. In $\ip f{(I-P)z}$ each
crossing edge costs $O(\rho)$ unless incident with $Z$, and there
are only $O(\rho)E(f)$ exceptions by~\eqref{loss}. Use \cref{smooth}
for $\ip f{Pz}$ and~\eqref{few} for the final sum. Since only
$O(\rho)E(f)$ cut edges were lost, we obtain~\eqref{B} with
$\gamma=O(\rho\ln D)$. Complements give the other sides.
\end{proof}

\begin{lemma}[Signing any edge subset]\label{sign}
Assume \eqref{P}, with $D/4\le d_x\le4D$. Given any $F\subseteq E(H)$ and
fixed $\varepsilon>0$, for $D/r$ sufficiently large one can sign $F$ so that
the signed edges of each block are split as evenly as possible and
\begin{align}
 \left|\sum_{e\ni x}\sigma_e\right|&\le \beta d_x,\qquad
 \left|\sum_{xy\in F}\sigma_{xy}(\nabla_{xy}f)^2\right|\le\varepsilon E(f)
       &&\text{for all real }f,\label{sign1}\\
 \left|\sum_{x\in S}\epsilon_x\sum_{e\ni x}\sigma_e\right|
       &\le C\beta\ln D\,|\bd_H S| &&\text{for all }S,\label{sign2}
\end{align}
where $\beta=D^{-1/20}$, $C$ is absolute, $\sigma_e\in\{-1,1\}$ on $F$ and
$\sigma_e=0$ elsewhere.
\end{lemma}
\begin{proof}
Pair incidences in $F$ at each vertex. On the right, pair within each
block first, then among the remaining incidences. Leave at most one
unpaired incidence per vertex. These pairings decompose $F$ into trails.
Put $L=\ceil{10/\beta}$. Along each trail partition the left pairings
into consecutive groups of size in $[L,2L)$, ignoring trails with fewer
than $L$ such pairings. Break one pair per group, at most
$\ceil{d_x/(2L)}$ times at $x$. Indeed, distributing one unit per
group uniformly over its pairings respects these capacities, so Hall's
theorem gives an integral assignment. The resulting trails have length
at most $10L$ and at most $1+2\ceil{d_x/(2L)}\le\beta d_x$ incidences
are unpaired at $x$. Alternate signs along each trail with independent
fair starts. Closed trails have even length, so the degree and block
bounds hold.

Let $A_\sigma$ be the signed adjacency matrix. We claim that for any
fixed $\xi>0$, $\|A_\sigma\|\le\xi D$ with high probability when $D/r$
is large. Put $\alpha=\max\{10\sqrt{rD},D^{3/4}\}$. For disjoint $U,V$
with $s=|U|+|V|\le T^2$, the signed sum between them has modulus
at most $\alpha\sqrt{|U||V|}$ by $5r$-degeneracy and the norm argument
of~\eqref{walk}. For larger $s$ with $H[U\cup V]$ connected, the sum
is a linear combination of independent signs with coefficients bounded
by $10L$ and total absolute value at most $4D\min\{|U|,|V|\}$.
Hoeffding bounds the failure probability by $2\exp(-c\sqrt D\,s/L)$.
There are at most $m(4D)^{2s}2^s$ choices by tree traversal. A union
bound suffices, and summing over components gives the general case
by Cauchy--Schwarz. Since the absolute row sums are at most $4D$,
the discrepancy bound of Bilu and Linial~\cite{BL} gives
$\|A_\sigma\|\ll\alpha(1+\ln(4D/\alpha))$, as claimed.

On $\cL$, with high probability,
\[
 \left|\sum_{xy\in F}\sigma_{xy}(\nabla_{xy}g)^2\right|\le\beta E(g),
 \qquad
 \sum_x\frac{1}{d_x}\left(\sum_{y\sim x}\sigma_{xy}\nabla_{xy}g\right)^2\le\beta^2 E(g).
\]
For the first use \eqref{matrix} on the positive edges, of mean energy
$E_F(g)/2$. For the second each summand is at most $E_x(g)$, and its
expectation is at most $(10L/d_x)E_x(g)$ by grouping by trail. Both have
bounded dependence. For $f=g+h$ the signed energy of $h$ is bounded by
$(\beta+4\xi)\vnorm h^2$ by the diagonal and adjacency bounds, and the mixed
term by $2\beta\vnorm h\sqrt{E(g)}$. Since $\vnorm h^2\le2E(h)$, this gives
\eqref{sign1} for small $\xi$.

Finally put $z_x=\epsilon_x\sum_{e\ni x}\sigma_e/d_x$. This is centred,
bounded by $\beta$ and has dependency degree $O(DL)$. For a smaller cut
indicator, $\ip fz=\ip f{(I-P)z}+\ip f{Pz}$ costs at most $2\beta E(f)$ for
the first term and $O(\beta\ln D)E(f)$ for the second by \cref{smooth} and
\eqref{P}. Since $\ip{\1}{z}=0$ by bipartiteness, complements give
\eqref{sign2} for every cut.
\end{proof}

\begin{proof}[Proof of \cref{block} assuming \cref{ham}]
Let $G,D_*,a$ be as in \cref{block}. Choose a nonempty induced subgraph
$J$ maximising $e(J)/(|J|b(|J|))$, where $b(s)=1+\ln s/(2T)$.
Comparison with $G$ gives $e(J)/|J|\ge D_*/3$, and comparison with
each one-vertex deletion gives minimum degree at least $D_*/3$.
For $1\le s=|S|\le m/2$, $m=|J|$, maximality on both sides gives
\[
 |\bd_J S|\ge \frac{e(J)}{m b(m)}
    \big(m b(m)-s b(s)-(m-s)b(m-s)\big)\gg D_*s/T .
\]
Thus \eqref{P} holds by Cheeger's inequality~\cite{Cheeger}.

\head{Choosing the common set}
Apply \cref{sample} with $p_x=d_J(x)/D_*$, $D=D_*$ and $\nu=1/20$. On the
sampled set $S$, give each edge $xy$ weight
$w_{xy}=1/(16p_xp_y)\in[1/16,9/16]$. Its weighted degrees are
\[
         \sum_{y\in S:y\sim x}w_{xy}
        =\frac{(1\pm D_*^{-1/16})d_J(x)}{16p_x}
        =(1\pm D_*^{-1/16})D_*/16 .
\]
The ordinary degrees lie in $[D_*/12,D_*]$ for large $D_*$. Round the weights
to zero or one by \cref{sign} on the fixed host $J[S]$, with $D=D_*/3$ and
$\varepsilon=1/100$. First approximate within $D_*^{-1}$ by dyadics of common
denominator $2^l$. At level $j=l,\dots,1$ sign the edges with odd numerator at
denominator $2^j$ and add $2^{-j}\sigma$ to their weights. The weights stay in
$[0,1]$. Since $\sum_{j\ge1}2^{-j}=1$, the energy error on every function is
at most $(\varepsilon+D_*^{-1})E_{J[S]}$, and the degree error at $x$ is
$O(D_*^{-1/20})d_{J[S]}(x)$. Since the original energy dominates
$E_{J[S]}/16$, the rounded graph inherits \eqref{P}. Its degrees are $(1\pm
O(D_*^{-1/20}))D_0$ with $D_0=D_*/16$. Apply \cref{balance} with
$\rho=D_0^{-1/24}$ to obtain \eqref{B} with error at most $D_0^{-1/40}$. This
fixes the common vertex set.

\head{Bisections}
Apply \cref{sign} to all edges with $\varepsilon=10^{-3}$. Both halves inherit
\eqref{P} by \eqref{sign1}. For an indicator, \eqref{sign1} gives each half at
least $0.999/2$ of the cut. By \eqref{sign2} the new errors in \eqref{B} at
degree $D/2$ are at most
\[
 \frac{\gamma+C D^{-1/20}\ln D}{0.999}
       \le (D/2)^{-1/40}\qquad(\gamma\le D^{-1/40})
\]
for large $D$, since $0.999\cdot2^{1/40}>1$. After $i$ bisections the
reference degree is $(A/16)2^{a-i}$ and blocks have size at most $2^{a-i}$.
Their ratio stays at least $A/16$. At $i=a$ all blocks are singletons. Apply
\cref{ham} to any $k$ of the $2^a$ spanning classes. All requirements on $A$
are absolute, and the number of applications is fixed for fixed $k$.
\end{proof}

\section{Perfect matchings and path covers}\label{matching}

Let $H$ be as in \cref{ham} and put $m=|H|$. From now on $P$, distances
and balls refer to $H$ unless otherwise specified. Here \eqref{P}
and~\eqref{B} hold
with $D=d$, $\gamma=d^{-1/40}$, and we have singleton blocks with
$g_0=\girth(H)-1$. All comparison constants in $D\asymp d$ below are
fixed before $d$ is chosen. Put
\begin{equation}\label{scales}
 u=\ceil{10^4\log_d T},\quad K=d^u,\quad \ell=100u,\quad
 t_1=10^5u,\quad t_2=100t_1,\quad h=1000t_2 .
\end{equation}
Thus $K\ge T^{10^4}$ and eventually the girth exceeds $1000h$. By
\eqref{walk}, $\max_{x,y}P^\ell(x,y)\le K^{-43}$. Take $d$ sufficiently large
that $\nu^{-2\ell}\le T$.

\head{Walks with fixed ends}
For a Markov chain $Q$ on at most $e^T$ states with stationary law $\pi$
comparable to uniform, assume the norm on mean-zero functions in $L^2(\pi)$ is
$\le1-c/T^2$. For $\tau=\ceil{C T^3}$ with $C$ sufficiently large,
\begin{equation}\label{mix}
            \tfrac12\pi(y)\le Q^j(x,y)\le\tfrac32\pi(y)
            \qquad(j\ge\tau).
\end{equation}
Indeed, the pointwise error is at most
$(1-c/T^2)^j\sqrt{\pi(y)/\pi(x)}$ by applying the norm bound to
$\1_{\{y\}}-\pi(y)$. We call a walk of length $3\tau$ conditioned on
both endpoints a \emph{bridge}. A prefix of length at most $2\tau$
has probabilities at most three times those of the ordinary walk
from its start, by dividing the probability of completing it by that
of the prescribed endpoint. The same holds from the other end for
the reversed chain. If at least $\tau$ steps separate a prefix and
a suffix, their joint law is similarly dominated by three times the
product of the two unconditioned laws.

Granet and Joos~\cite{GJ} combined switchings and mixing to study
uniform perfect matchings in dense regular robust expanders. Here we
use a weighted distribution to allow conditioning on a locally sparse
set of matching edges.

\begin{lemma}[Conditional partner bound]\label{partners}
Let $J\subseteq H$ satisfy~\eqref{P} and~\eqref{B} at degree $D\asymp d$
with error at most $1/2$. There is a distribution on perfect matchings
$F$ of $J$ with the following property. If $F_0$ is an extendible
partial matching whose endpoint set $S$ satisfies
\[
       |S\cap B_H(x,l)|\le10(2l+1)
                 \qquad(x\in V(H),\ 1\le l\le u),
\]
then $\Pr(e\in F\mid F_0\subseteq F)\le C/d$ for every edge $e$ disjoint
from $S$. Here $C$ depends only on the degree comparison.
\end{lemma}
\begin{proof}
Normalise the weights from~\eqref{B} on $J$ to weighted degree one,
writing $p_{xy}\asymp1/d$ on edges and $p_{xy}=0$ otherwise. Draw
$F$ with probability proportional to
\[
                     W(F)=\prod_{e\in F}p_e(1-p_e).
\]
The normalising constant is the permanent of the matrix in
Schrijver's inequality~\cite[Section~4]{Schrijver}. Here the factors
$1-p_e$ will cancel the cost of avoiding the current partner.

Fix $F_0$ and $e=xy$ as above, with $x$ on the left. For every
completion $F$ containing $e$ we will switch along a cycle through
$x$ to obtain a completion avoiding $e$.

\head{A chain for each completion}
Index the $N$ matched pairs by the left vertices $i$, with right partners
$F(i)$. Put $s_i=p_{iF(i)}$ and
\[
 Q_F(i,j)=\frac{p_{iF(j)}}{1-s_i}\quad(i\ne j),\qquad Q_F(i,i)=0,\qquad
 L_F=(I+Q_F)/2 .
\]
The stationary law of $Q_F$ is $\pi_i=(1-s_i)/\sum_j(1-s_j)$. The lazy chain
$L_F$ satisfies \eqref{mix} with the same $\tau$ for every $F$. Indeed,
\[
 \|L_F f\|_\pi^2\le\|f\|_\pi^2-\tfrac14\sum_{i,j}\pi_i Q_F(i,j)(f_i-f_j)^2.
\]
The sum is the weighted energy on $J$ of the function taking value $f_i$ on
both ends of pair $i$, divided by $\sum_i(1-s_i)$. Thus it dominates a
constant times $T^{-2}\operatorname{Var}_\pi f$ by \eqref{P} and weight
comparison.

A move $i\to j$ traverses $i,F(j),j$. The reverse kernel has entries
$p_{jF(i)}/(1-s_i)$ for $i\ne j$, traversing $i,F(i),j$. In either time
direction $l$ moves of the non-lazy chain expand to a nonbacktracking
alternating walk of length $2l$ in $J$. For $1\le l\le u$ the walk is simple
and its endpoints determine it uniquely in the tree ball, so every entry of
either $l$-step kernel is at most $(C/d)^l$. For later times this bound with
exponent $u$ persists by averaging.

\head{Admissible switches}
Consider an $L_F$-bridge from $x$ to $x$. We claim that with
probability at least $1/2$, suppressing stays leaves a simple directed
cycle of positive length avoiding all exposed pairs.

Put $r=\floor{u/2}$. In an unconditioned prefix or reversed suffix
the probability of hitting an exposed pair is at most
\[
        \sum_{j=1}^r10(4j+1)(C/d)^j+3\tau\cdot10(4r+1)(C/d)^r.
\]
Indeed, count actual moves, whose times are decided by independent
fair coins. At move $j\le r$ the exposed left vertices within reach
lie in $B_H(x,2j)$. For later moves condition on the state $r$ moves
earlier and use its $2r$-ball. Since $(C/d)^r\le K^{-0.4}$, the
display is $O(1/d)+o(1)$. By the bridge comparison the probability
of hitting an exposed pair is less than $1/4$ for large $d$.

The conditional probability of no move is $O(N2^{-3\tau})=o(1)$.
Otherwise, failure of simplicity gives two times with equal states
and a move both between and outside them. If the gap is less than
$\tau$, both lie in a prefix or suffix of length $2\tau$. In the
corresponding unconditioned walk a return with a move requires more
than $u$ moves by girth and, given the move count, has probability at
most $(C/d)^u$.

For a gap of at least $\tau$, compare the outer pieces to independent
forward and reverse walks from $x$. Condition on their move counts.
If the endpoints agree and the total count is positive, it exceeds
$u$, since otherwise concatenation gives a short nonbacktracking
alternating closed walk. One walk has thus made at least $r$ moves
and costs at most $(C/d)^r$ for a prescribed endpoint. The bridge
comparison and a union bound give an error $O(\tau^2(C/d)^r)=o(1)$.

\head{Reversing the switch}
By~\eqref{mix} the admissible trajectories have unconditioned mass
at least $c/N$. For each such trajectory $\omega$ give every state
on the cycle the old partner of the next state. The resulting matching
$F'$ contains $F_0$ and avoids $e$. The reversed trajectory switches
$F'$ back to $F$, so the map on matching--trajectory pairs is injective.
Evaluating the reversal under the forward chain of $F'$ gives
\begin{equation}\label{reverse}
        W(F)\Pr_{L_F,x}(\omega)
       =W(F')\Pr_{L_{F'},x}(\overleftarrow\omega).
\end{equation}
Indeed, apart from the common lazy factors, each changed vertex $i$
contributes $p_{iF(i)}p_{iF'(i)}$ on both sides. For fixed $F'$ the
first actual reverse move must go to $F'^{-1}(y)$. The probability
of this and return at time $3\tau$ is $O(1/(dN))+2^{-\tau}$, by
\eqref{mix} if the move occurs by time $\tau$ and by the probability
of waiting otherwise. Summing~\eqref{reverse}, the mass of completions
containing $e$ is at most $O(1/d)$ times that of the others. This also
applies to exact histories of adaptive partner queries, since they
merely fix the revealed edges.
\end{proof}

We use the following tail bound. For sequential choices $0\le X_i\le b$
and predictable upper bounds $m_i$ on their conditional means,
\begin{equation}\label{trace}
    \Pr\left(\sum_i X_i>2\sum_i m_i+a\right)\le e^{-a/b}.
\end{equation}
Indeed, $\exp(\sum_{i\le j}(X_i-2m_i)/b)$ is a supermartingale by convexity of
the exponential on $[0,1]$.

\begin{lemma}[Path covers]\label{covers}
Suppose a perfect matching $M$ and a graph $J$ as in \cref{partners}
have the same nonempty vertex set in $H$ and disjoint edge sets.
For each of the following requirements there is a spanning linear
forest containing $M$ that meets it.
\begin{enumerate}[label=(\roman*)]
\item\label{basecase} Every path has at most $K^9$ vertices and meets each
radius-$20\ell$ ball in a single interval or the empty set. The end set $P_0$
has $\beta_\ell(P_0)\le K^{-7}$.
\item\label{restcase} Its ends split into two classes $A_1,A_2$ such that
$|A_i\cap B_H(x,2t_i)|\le d^{t_i/4}$ for $i=1,2$ and all $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
Contract the edges of $M$ into pairs and direct the matching $F$
sampled by \cref{partners} from right to left. This gives directed
cycles. Put $L=\ceil{K^8}$ for (i) and $L=\ceil{d^{5t_1}}$ for (ii),
both at most $d^{t_2}$. From each pair follow the cycle for up to
$4L$ steps. Stop at the first time two visited pairs at least $h$
steps apart are within distance $40\ell$ of each other, taking the
minimum over their vertices. If this happens, call the starting pair
\emph{bad} and the stopped walk its \emph{record}. After all records have been
determined, cut the outgoing edge of
every bad pair.

Every cycle of at most $4L$ pairs is broken, as a repetition takes more than
$h$ steps by girth. Every surviving segment of at most $4L$ pairs expands to a
path meeting each indicated ball in at most one interval. Indeed an excursion
outside the ball would give two different paths between vertices in it, one of
length at most $40\ell$ inside. By girth the excursion has length $>2h+1$, so
the outgoing edge at its initial pair would have been cut.

\head{Forced ends}
Put $p=d^{-100t_2}$. For any prescribed ordered list of $s=\ceil{T^2}$
starts, the probability that all have records at mutual distances
$>2u$ is at most $p^{s/2}$. Include both vertices of each visited
pair in a record. Explore in order, abandoning the exploration if
separation fails. A ball of radius $l\le u$ meets at most one record.
Except for its final pair, any two visits to the ball are less than
$h$ steps apart by the stopping rule. The segment between the first
and last such visits coincides with the tree path in the ball by
girth. The ball sees at most $2l+1$ vertices plus two from the final
pair. Thus the exposure condition of \cref{partners} holds before
every query.

At a new pair the right vertex is fresh, as we entered on the left.
For a proposed first return at step $j$ to within $40\ell$ of step
$i\le j-h$, expose through $j-h$. There are at most $2(3d)^{40\ell+1}$
possible final pairs. Each determines at most one continuation of
$h$ steps since the expanded walk does not backtrack and its last
$2h$ edges lie in a tree ball. Each required partner has conditional
probability at most $C/d$. Summing over $i,j$, the conditional chance
of a separated record is at most
$2(4L+1)^2(3d)^{40\ell+1}(C/d)^h\le\sqrt p$. Iterating over exact
histories proves the assertion.

For any prescribed family of at most $2m$ nonnegative weight functions
$\omega$ on $V(H)$ we may simultaneously bound the weight of the forced ends
(ends of deleted edges) by
\begin{equation}\label{forced}
                K^3 L^2\|\omega\|_\infty+p^{1/4}\|\omega\|_1 .
\end{equation}
Indeed, give a pair the weight of the union of its vertices and their
neighbours in $H$. Total pair weight is $\le(2d+1)\|\omega\|_1$ and the bad
pairs account for every forced end. The expected sum of products of pair
weights over ordered lists admitting separated records is at most
$((2d+1)\sqrt p\,\|\omega\|_1)^s$. Conversely, each vertex occurs in at most
$4L+1$ records by unique predecessors. After fewer than $s$ choices separation
excludes pair weight at most
\[
      2s(4L+1)^2(3d)^{2u}(4d+2)\|\omega\|_\infty\le K^3 L^2\|\omega\|_\infty .
\]
If \eqref{forced} fails, each choice still has available weight
$>p^{1/4}\|\omega\|_1$, so the sum of products is at least
$(p^{1/4}\|\omega\|_1)^s$. Markov's inequality and a union bound suffice since
$((2d+1)p^{1/4})^s=o(e^{-T})$.

\head{Optional cuts}
Group successive remaining $F$-edges in each component into groups of sizes in
$[L,2L)$, merging a short remainder, leaving components of fewer than $L$
edges alone. Cut one uniformly random edge per group independently. This
leaves paths of at most $4L$ pairs. The new ends have weight at most
$2\|\omega\|_1/L+2T^2\|\omega\|_\infty$ simultaneously, by \eqref{trace} and a
union bound.
For (i) use the rows of $P^\ell$, of maximum $K^{-43}$, in both estimates. For
(ii) use indicators of balls of radii $2t_i$, of size at most $d^{3t_i}$. Put
optional ends in $A_1$ and forced ends in $A_2$. Indeed
$2d^{3t_1}/L+2T^2\le d^{t_1/4}$ and $K^3 L^2+p^{1/4}d^{3t_2}\le d^{t_2/4}$.
\end{proof}

\section{Joining at fixed terminals}\label{connect}

We first join one prescribed list of pairs by the random walk method
of Broder, Frieze and Upfal~\cite{BFU}. We then choose a list that
allows us to close the paths for every pairing of their ends.

\begin{lemma}[Disjoint connections]\label{route}
Fix a sufficiently small $\delta>0$, take $\nu<\delta/100$ and let $d$ be
sufficiently large. Suppose $B$ satisfies the hypotheses of \cref{deletion}
with small $\eta$. For $A\subseteq B$ with $\beta_\ell(A)\le K^{-5}$, any
pairing of $A$ can be joined by paths with disjoint, nonempty interiors
outside $B$. Their interiors have union $Z$ satisfying $\max_x
P(x,Z)\le\delta$ and $\beta_\ell(Z)\le T^{-10}$.
\end{lemma}
\begin{proof}
Take $\theta=\delta/20$. Since $H-B$ satisfies \eqref{P}, \cref{sample} gives
$J\subseteq V(H)\setminus B$ such that $H[J]$ has \eqref{P} and
$P(x,J)\in[\theta/3,2\theta]$ for all $x$, using the extra rows
$N_H(x)\setminus B$. Take a disjoint $I$ outside $B$ with the same
neighbourhood bounds by independent sampling of density $\theta$ on the
remainder and the local lemma (failure $e^{-\Omega_\theta(d)}$, dependency
$O(d^2)$). Interiors in $I\cup J$ suffice for the first bound.

Write $X_i$ for the vertices at distance at most $i$ from $A$, $X=X_u$.
Following shortest paths gives
\[
 \1_X\le\sum_{i=0}^u(2d)^i P^i\1_A,\qquad
 \beta_\ell(X)\le(2d)^{u+1}K^{-5}\le K^{-3}.
\]
Let $Q=P[X,X]$ be the principal submatrix on $X$. Row sums of $Q^\ell$ are at
most $K^{-3}$ by counting walks staying inside. By self-adjointness in the
degree inner product, $\|Q\|_{d\to d}\le K^{-3/\ell}=d^{-0.03}$. Thus any
$S\subseteq X_{u-1}$ with $Y=N_H(S)\cap I\subseteq X$ satisfies
\[
 \theta d|S|/6\le\ip{\1_S}{P\1_Y}
        \le 2d^{0.97}\sqrt{|S||Y|},
\]
and likewise for $J$. In particular $|Y|\ge b|S|$ with $b=\ceil{d^{0.02}}$.
Hall's theorem assigns every possible parent in $X_{u-1}$ $b$ distinct
children in each set, with no shared child. Grow trees of depth $u$ from $A$,
using $I$ until the last level and $J$ there. They are disjoint, since a child
has a unique parent and roots are outside both sets. Each tree has at least
$K^{0.02}\ge T^{200}$ leaves.

For each prescribed pair choose a uniform leaf at each end independently and
join them by a bridge in the lazy walk on $H[J]$, erasing loops. The lazy walk
has the required norm bound by \eqref{P}. Let $w_i(y)$ be the probability the
resulting path for pair $i$ uses $y\in J$, including leaves. Then
\[
             \sum_i w_i(y)\ll T^{-197},\qquad
             \sum_y w_i(y)\ll T^3.
\]
Indeed at either end the sum of starting probabilities over the pairs is at
most $T^{-200}$ pointwise. Each walk power has bounded column sums by
stationarity, so the prefix and suffix bounds give the result on summing over
times.

Take the $w_i$ and the rows of $P^\ell$ restricted to $J$ as test functions
$\omega$. For the set $Y$ used so far in $J$, track $\sum_{y\in Y}\omega(y)$
for each test. Draw each path conditional on avoiding the previous ones,
stopping if any test exceeds $T^{-10}/2$. Before stopping acceptance is at
least $1/2$ by the test $w_i$. Since each path uses $O(T^3)$ vertices and
$\|\omega\|_\infty\ll T^{-197}$, a single increase is $O(T^{-194})$ and the
sum of conditional means is at most $2\sum_y\omega(y)\sum_i
w_i(y)=O(T^{-194})$. Taking zero increments after stopping, \eqref{trace}
gives failure probability $o(e^{-T})$ per test. Hence all paths can be drawn.
Extend along the trees. These segments meet $J$ only at their selected leaves
and cost at most $\beta_\ell(X)$ in the last bound.
\end{proof}

The next construction adapts the Hamilton routers of Bowtell,
Montgomery, M\"uyesser and Pokrovskiy~\cite[Section~3.1]{BMMP}
and M\"uyesser~\cite[Section~4]{Muyesser} to arbitrary pairings
and switches on long even cycles.

\begin{lemma}[Switches]\label{switch}
Given $2s$ terminals, $s\ge1$, and $s-1$ disjoint even cycles of length $\ge4$
avoiding them, one can pair all the terminals and cycle vertices together so
that the following holds. Replace the pairs by fixed paths with nonempty,
mutually disjoint interiors avoiding those vertices. For \emph{any} outside
pairing of the terminals, one alternating matching on each cycle can be chosen
so that these paths, the chosen edges and the outside pairing make a single
cycle.
\end{lemma}
\begin{proof}
Label the terminals as $s$ inputs and $s$ outputs. Start with $s$ strands
linking equal labels. Put one switch between strands $i$ and $i+1$ for $1\le
i<s$, in that order. A four-cycle $I_1 O_1 I_2 O_2$ has two alternating
matchings, joining entries to exits straight or crossed. Lengthen it by
replacing $l,x,r$ with $l,z,x,w,r$ and pairing $z,w$ by a fixed path. In one
setting $lx$ becomes $l,z,\ldots,w,x$ and in the other $xr$ becomes
$x,z,\ldots,w,r$. Repeat to use the given cycle. On each strand pair the input
to its first entry, each exit to its next entry, and the last exit to the
output, or pair the terminals directly on an unused strand. Each vertex
belongs to precisely one fixed pair.

Start with all switches straight and add the outside pairing.
Process the switches in order, crossing whenever the two straight
connections lie in different cycles. Such a change merges two cycles,
so vertices once in the same component stay together. Each original
strand therefore remains in a single component, and consecutive
strands are in the same component after their switch is processed.
The final cycle contains every vertex.
\end{proof}

\section{Attaching two ends at once}\label{attach}

We use rotations of linear forests as in~\cite{rot}. Each path has two end
labels, both at the same vertex for a singleton. Relation degrees count all
related vertices, including the vertex itself.

\begin{lemma}[Separating ends]\label{separate}
Let $H[W]$ have minimum degree $\ge d/2$ and admit a cover as in
\cref{covers}(ii). For any symmetric relation of degree at most $K^{2000}$
including equality, $H[W]$ has a spanning linear forest whose end labels
occupy pairwise unrelated vertices.
\end{lemma}
\begin{proof}
Start with the cover in \cref{covers}(ii) and process the original
labels in order, skipping removed labels. For an active label of
class $i$ try $t_i$ rotations. From the current end $w$ choose a
uniform neighbour $v$ in $H[W]$, excluding the forest neighbour of $w$ (if
any) and the preceding pivot. There are at least $d/5$ choices.
If $v$ is isolated, add $wv$, consume the active label and one at $v$,
and finish. Otherwise delete an edge $vw'$ of the forest, towards
$w$ if on the same path and by a fixed rule otherwise, and add $wv$.
This leaves a linear forest and moves the active label to $w'$.
All other surviving labels stay put. If $w'$ becomes isolated, it
carries both the active label and its old end label.

The trace $w,v,w',\ldots$ does not backtrack and lies in a tree ball.
Given the past, let $\pi_j(z)$ be the probability of completing all
rotations of trial $j$ at $z$ before imposing any rejection rule,
and put $\pi_j=0$ for a skipped trial. The endpoint determines the
trace, so $\pi_j(z)\le(5/d)^{t_i}\le d^{-0.9t_i}$ and vanishes
beyond distance $2t_i$ from the original position. By the two
ball counts, along every history
\begin{equation}\label{columns}
                     \sum_j\pi_j(z)\le\sum_i d^{-0.65t_i}\le d^{-t_1/2}.
\end{equation}

Keep forbidden all vertices related to any completed position,
even if its label is subsequently removed. Write $F$ for this growing
set. Put $s=\floor{t_1/10}$, $\alpha=(5/d)^s$ and track
$Y_y=\alpha|F\cap B_H(y,2s)|$ for every $y$. Stop if any $Y_y$ reaches
$1/3$. Otherwise condition the entire trial on either a join at an
isolated vertex or a completion outside $F$. This event has probability
at least $2/3$. Indeed, expose all but the final $s$ rotations if the
trial lasts that long. From their starting point $y$ each specified
endpoint costs at most $\alpha$, so rejection has probability at most
$Y_y$.

Each increase of $Y_y$ is at most $\alpha K^{2000}<T^{-2}$. Conditioning on
acceptance inflates probabilities by at most $3/2$. Thus by symmetry of the
relation and \eqref{columns}, the sum of the conditional expected increases is
at most
\[
 2\alpha (3d)^{2s} K^{2000} d^{-t_1/2}< T^{-2},
\]
since $K^{2000}=d^{t_1/50}$. Equation~\eqref{trace} with zero increments after
stopping and a union bound over $y$ give a run without stopping. Surviving
labels are then pairwise unrelated.
\end{proof}

\begin{lemma}[Alternating connections]\label{alternate}
Let $U$ have a cover by \emph{base paths} as in \cref{covers}(i),
containing a perfect matching $M$. Suppose $H[U]$ has a spanning
subgraph $J$ edge-disjoint from the paths and satisfying~\eqref{P}
and~\eqref{B} at degree $D\asymp d$ with error at most $1/2$. Assume
every vertex outside $U$ has a neighbour in $U$. Let $W$ be disjoint
from $U$, with equally many vertices in each part, and satisfy the
hypotheses of \cref{separate}. Then $H[U\cup W]$ has a spanning
linear forest with end set exactly $P_0$.
\end{lemma}
\begin{proof}
We may assume $W\ne\varnothing$. For $x\in W$ let $D(x)$ consist
of the vertices reachable in $H$ in at most $3\ell$ steps, followed
by an optional jump along a single base path to any vertex on it,
then at most $3\ell$ further steps. Relate $x,y$ if $D(x)\cap D(y)$
is nonempty. This relation has degree at most
$((3d)^{6\ell+2}(1+K^9))^2\le K^{2000}$ by reversibility of the
allowed moves. Apply \cref{separate}. The forest has equally many
ends on the two sides, since the number on a side is twice its size
minus the number of forest edges. Pair the ends arbitrarily from
right to left.

\head{The walk on matching edges}
Regard the edges of $M$ as states. State $i$ has left and right vertices
$l_i,r_i$. Give $J$ weights $w\in[1/2,3/2]$ of constant weighted degree $D$ as
after \eqref{B}. Put $Q(i,j)=w(r_i l_j)/D$, with zero for absent edges. This
matrix is doubly stochastic and satisfies \eqref{mix}. Indeed bounded weights
preserve \eqref{P} by comparison. The weighted walk on $J$ has off-diagonal
blocks $Q,Q^{\mathsf T}$, so its second largest eigenvalue is the second
singular value of $Q$, at most $1-c/T^2$.

Colour each state by its base path, so each colour occurs at most $K^9$ times.
A walk expands by traversing each $l_i r_i$ then using $r_i l_j$ in $J$ to
reach the next state. In either direction any segment of at most $\ell$ steps
uses distinct colours. The expanded segment is nonbacktracking in a tree ball
of radius $20\ell$. A repeated colour would force an edge of $J$ onto the
unique subpath between two occurrences, since the base path meets the ball in
one interval. Also a prescribed final state determines at most one such walk
of length $\ell$ from a given start. Consequently
\begin{equation}\label{atom}
 \max_{i,j}\{Q^\ell(i,j),(Q^{\mathsf T})^\ell(i,j)\}
       \le (C/d)^\ell\le K^{-90}.
\end{equation}

For each paired right end $x$ and left end $y$, fix neighbours $l_a,r_b$
respectively in $U$. Take a $3\tau$-step bridge in $Q$ from $a$ to $b$ as in
\eqref{mix}. Do this independently for all pairs. Call a position fewer than
$\ell$ steps from either end \emph{near} that end and all other positions
\emph{middle} positions. Near positions of distinct ends cannot have the same
colour, even across different possible walks, since $D(x)$ contains every
vertex of every base path met near $x$.

\head{Avoiding repeated colours}
In one bridge, positions at distance at most $\ell$ have distinct
colours. For a larger gap within a prefix or suffix of length $2\tau$,
the probability of agreement is at most $3K^9K^{-90}$ by the bridge
comparison and~\eqref{atom}, which persists for longer walks by
averaging. Otherwise the gap is at least $\tau$ and we use the
product comparison. If both positions are near, equality is
impossible. Otherwise one of the two independent walks has run for
at least $\ell$ steps, giving the same bound. The probability of a
repeated colour is therefore $O(T^6K^{-81})$.

Now fix a bridge $R$. At any fixed middle time the probabilities of
visiting a given state sum over all other bridges to at most $3K^{-90}$,
hence to at most $3K^{-81}$ for a given colour. Indeed, for unconditioned
walks from the prescribed starts the supports at step $\ell$ are
disjoint by the sets $D(x)$. The sum is pointwise at most $K^{-90}$
by~\eqref{atom} and stays so by double stochasticity. Use the prefix
or reversed suffix comparison as appropriate. Thus by independence
the sum of probabilities that $R$ shares a colour with a middle
position of another bridge is $O(T^6K^{-81})$.

It remains to compare a middle position of $R$ with near positions
of all other bridges. Work from the nearer end and use the bridge
comparison. In the unconditioned walk, condition on the state $v$
exactly $\ell$ steps earlier. Among all possible colours after those
steps, at most one other end $x$ can use any of them near it. Indeed,
a shared colour puts $l_v$ in $D(x)$ by going to the near occurrence,
jumping along the base path and reversing the last $\ell$ steps,
with at most $2\ell+1$ edges on either side of the jump. The sets
$D(x)$ are disjoint.

Thus $v$ determines the only possible end $x$ before the next
$\ell$ steps are sampled. If it exists, condition also on its bridge,
fixing at most $\ell$ colours near $x$. By~\eqref{atom} the walk
from $v$ has probability at most $\ell K^{-81}$ of hitting one of
these colours at step $\ell$. Restoring the bridge comparison and
summing over middle positions of $R$ gives $O(T^3\ell K^{-81})$.

Apply the asymmetric local lemma to the events of a repeated colour in one
bridge or a common colour in two. The sum of event probabilities involving any
one bridge is $o(1)$, and disjoint sets of bridges give independent trials.
Thus twice each event probability is a valid local lemma parameter (the
product over neighbours exceeds $1/2$). This yields a choice with all colours
distinct.

\head{Exchange}
For a bridge $i_0=a,\ldots,i_t=b$ write $L_j=l_{i_j}$ and $R_j=r_{i_j}$.
On the alternating path $xL_0R_0L_1R_1\cdots L_tR_t y$, delete the
matching edges $L_jR_j$ from the base paths and add all the other
edges, as in \cref{fig:exchange}. Do this for all bridges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    point/.style={circle,inner sep=0pt,minimum size=4.2pt,fill=black},
    terminal/.style={circle,inner sep=0pt,minimum size=5pt,draw,fill=white},
    insert/.style={line width=1.25pt},
    remove/.style={densely dashed,line width=.75pt}]
  \foreach \i/\a/\b in {0/1.5/2.85,1/4.45/5.8,t/8.8/10.15}{
    \draw (\a,1.10) -- (\a,0);
    \draw (\b,0) -- (\b,-1.10);
    \draw[remove] (\a,0) -- (\b,0);
    \node[terminal] at (\a,1.10) {};
    \node[terminal] at (\b,-1.10) {};
    \node[point,label=below:$L_{\i}$] at (\a,0) {};
    \node[point,label=above:$R_{\i}$] at (\b,0) {};
  }
  \draw[insert] (0,0) -- (1.5,0) (2.85,0) -- (4.45,0)
       (5.8,0) -- (6.78,0) (7.82,0) -- (8.8,0) (10.15,0) -- (11.65,0);
  \node at (7.3,0) {$\cdots$};
  \node[point,label=below:$x$] at (0,0) {};
  \node[point,label=above:$y$] at (11.65,0) {};
\end{tikzpicture}
\caption{An alternating connection. Remove dashed edges and add thick
edges. Thin segments denote pieces of distinct base paths,
with open circles marking ends in $P_0$.}\label{fig:exchange}
\end{figure}

Every touched base path splits once into two pieces, each carrying
one original end, possibly a singleton. Each forest path on $W$
acquires one piece at each end, and each intermediate link joins two
other pieces. All these pieces are distinct, so no cycle is created.
Together with the untouched paths this gives precisely the end set $P_0$.
\end{proof}

\section{Completing the proof of \texorpdfstring{\cref{ham}}{the Hamiltonicity theorem}}\label{end}

\begin{proof}[Proof of \cref{ham}]
Choose $q,\delta>0$ sufficiently small for the absolute loss bounds below and
for \cref{route}, then $\nu<\min(q/4,\delta/100)$, then $d$ sufficiently
large, then $T$ large enough. All deletion estimates use $P,\cL$ of the
original $H$.

\head{Reserving the base paths}
Sample with density $q$ by \cref{sample}. The degrees on the sample are
$(1+O(d^{-1/40}))qd$ since \eqref{B} holds on $H$. Apply \cref{balance} there
at degree $qd$ with $\rho=(qd)^{-1/60}$, including the sampled neighbourhoods
of every vertex of $H$ as extra rows. This gives a balanced $U$ with \eqref{P}
and \eqref{B} on $H[U]$ of error $<1/20$, and
\begin{equation}\label{U}
   q/2\le P(x,U)\le2q,\qquad
   \sum_{x\in U}E_x(g)\le4qE(g),\qquad E_{H[U]}(g)\le2q^2 E(g)\quad(g\in\cL).
\end{equation}
The energy bounds persist under deletions. Bisect $H[U]$ and then one of the
halves by \cref{sign}. All three pieces have \eqref{P} and \eqref{B} at
degrees $qd/2$ or $qd/4$ with errors $<1/10$ by \eqref{sign1}--\eqref{sign2}.
Keep the first half for \cref{alternate}. Take a perfect matching in one
quarter and use the other quarter as $J$ for \cref{covers}(i). The resulting
base paths contain a perfect matching $M$ and hence have opposite ends. Write
$2s=|P_0|$. Since $\beta_\ell(P_0)\le K^{-7}$, stationarity and comparable
degrees give $s=O(m K^{-7})$.

\head{Choosing the switches}
Choose a set $V'$ outside $U$ with $\delta/3\le P(x,V')\le2\delta$ for all $x$
by independent sampling at density $\delta$ and the local lemma. In $H[V']$
find $\Omega(m/T)$ disjoint even cycles of length $O(T)$ greedily. Indeed
$|V'|=\Omega(m)$ and its initial minimum degree is at least $\delta d/6$.
While a sufficiently small constant fraction has been removed, average degree
remains $>6$, so pruning gives minimum degree at least three and a
breadth-first search gives a cycle of length $O(T)$.

Select each of these cycles independently with probability $K^{-6}$. With high
probability there are at least $s-1$ selected, since $m$ exceeds every power
of $T$ and $K/T\to\infty$. For each $x$, the $\ell$-step mass of the union has
mean $\le K^{-6}$ and independent contributions bounded by $O(T K^{-43})$.
Bernstein gives failure probability $o(e^{-T})$ for exceeding $2K^{-6}$. Keep
$s-1$ such cycles and write $C$ for their union of vertices. Thus
$\beta_\ell(C)\le2K^{-6}$ and $\max_xP(x,C)\le2\delta$.

\head{Joining the fixed pairs}
Apply \cref{switch} to $P_0$ and these cycles. Join its fixed pairs by
\cref{route} with forbidden set $U\cup C$. Indeed \eqref{U} and \eqref{thin}
give the deletion hypotheses, since $\nu^{-2\ell}\le T$, and
$\beta_\ell(P_0\cup C)\le K^{-5}$. For the union $Z$ of interiors, $B=C\cup Z$
satisfies $\max_x P(x,B)\le3\delta$ and $\beta_\ell(B)\le 2T^{-10}$. It is
balanced. Indeed, in any switch setting the fixed paths together with the
selected switch edges give degree one on $P_0$, two on $B$ and zero elsewhere.
Hence $2j(B)+j(P_0)=0$, and $j(P_0)=0$ since each base path has opposite ends.

\head{Covering the remainder}
Let $W=V(H)\setminus(U\cup B)$. It is balanced and nonempty since $P(x,U\cup
B)\le2q+3\delta<1$. Extend a smaller cut side $S\subset W$ by majority to
$f=\1_{S^*}=g+h$. Equations \eqref{U} and \eqref{thin} permit \eqref{loss} and
\eqref{few} with $\eta=4q+4\delta$ and $i=\ell$. Hence
\[
 \sum_{x\in U\cup B}(E_x(f)+d_xh_x^2)+d|B\cap S^*|
              \ll(q+\delta)E(f).
\]
Use \eqref{B} inside $H[U]$ and \eqref{U} to obtain
\[
 qd|j(U\cap S^*)|\le2E_{H[U]}(f)
 \le4 E_{H[U]}(g)+8\Delta(H[U])\sum_{x\in U}h_x^2
 \ll q(q+\delta)E(f).
\]
Here $\Delta(H[U])\le2qd$ by \eqref{B} on $H[U]$, and the implied constants
are absolute. Thus $d|j(S^*)-j(S)|$ and the change in each directed cut count
are $O(q+\delta)E(f)$, so \eqref{B} holds on $W$ with error $\le1/20$ for
small $q,\delta$, using complements as needed. Also \eqref{P} holds by
\cref{deletion}. Hence $H[W]$ has minimum degree $\ge d/2$ and one bisection
gives two spanning graphs satisfying \eqref{P} and \eqref{B} at degree $d/2$
with error $<1/10$. Take a perfect matching in one and apply \cref{covers}(ii)
with the other.

Finally, \cref{alternate} covers $U\cup W$ by paths ending exactly at $P_0$.
They give the outside pairing. The fixed paths have nonempty interiors in $Z$
and avoid $U\cup W$ except for their terminals, and the switches are on $C$.
\Cref{switch} therefore gives a connected spanning graph of degree two. This
proves \cref{ham} and hence \cref{main}.
\end{proof}

\section*{Acknowledgements}
The proof was obtained by GPT 6.3. The authors understand
the main ideas and overall structure of the proof and believe
it to be correct. A detailed verification of the proof and
a revision of its exposition are currently underway.

\Needspace{0.25\textheight}

\end{document}